\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm,headheight=15pt,headsep=7mm,footskip=13mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{link}{HTML}{18516A}
\usepackage[pdfencoding=auto,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Interderivability and computational complexity in three-valued logics},pdfauthor={Luca Pezzullo},pdfkeywords={many-valued logic, interderivability, substitution, constraint satisfaction, computational complexity},pdfsubject={Interderivability and computational complexity}}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.8em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\K}{\mathrm{K}_3}
\newcommand{\LP}{\mathrm{LP}}
\newcommand{\io}{\sqsubseteq}
\newcommand{\Pos}{\mathcal P}
\newcommand{\Neg}{\mathcal N}
\newcommand{\D}{D_\Gamma}
\newcommand{\op}[1]{\overline{#1}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\AC}{\mathsf{AC}^0}
\newcommand{\NL}{\mathsf{NL}}
\newcommand{\Pp}{\mathsf P}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\PS}{\mathsf{PSPACE}}
\newcommand{\EX}{\mathsf{EXP}}
\newcommand{\NE}{\mathsf{NEXP}}
\newcommand{\coNE}{\mathsf{coNEXP}}
\newcommand{\PPi}{\Pi_2^{\mathsf P}}
\newcommand{\EPi}{\Pi_2^{\mathsf{EXP}}}
\newcommand{\Single}{\mathsf{Realize}}
\newcommand{\Cover}{\mathsf{Cover}}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\LARGE\bfseries Interderivability and computational complexity\\[2pt] in three-valued logics\par}
\vspace{11pt}
{\large Luca Pezzullo\par}
\vspace{3pt}
University of Padova, Italy\\
\href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[3pt]
December 22, 2026
\end{center}
\vspace{3pt}
{\small\noindent\textit{Preface on the use of AI.} This work was developed with extensive use of OpenAI ChatGPT. The models contributed to the reductions and algorithms, the development and internal checking of the proofs, and the drafting, translation and revision of the manuscript. They also helped design, implement and run programs for finite checks.\par}
\medskip
\begin{quotation}\small
\noindent\textbf{Abstract.} Replacing a formula by an interderivable one can change the value of a three-valued context. We ask whether coordinated replacements over prescribed vocabularies can realize one intermediate target, and whether they can realize every such target. For every fixed finite family of monotone Boolean response functions, a signed dependency graph gives a five-case classification of both problems. For explicit profiles the single-target bounds range from constant-depth circuits to NP-completeness. Coverage can already be coNP-complete when a single target is decidable in nondeterministic logarithmic space. We also obtain tight bounds for formula inputs and for variable arity. At binary width we synchronize two implication paths to decide coverage in nondeterministic logarithmic space in the first two uniform cases on explicit profiles. The reductions use genuine projected valuations and work for both exact and designation observations in strong Kleene logic and the Logic of Paradox.
\end{quotation}
{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 03B50. Secondary 03B70, 68Q17.\par
\par}

\section{Why two realization problems arise}

In strong Kleene logic, $p$ and $p\vee(d\wedge\neg d)$ are interderivable. At $p=0$, $d=u$, their negations have values $1$ and $u$. If the same replacement occurs in several places, its effects cannot be prescribed independently. A further constraint arises when the permitted vocabulary hides some of the information available to the context.

We study the resulting range of a context. Its two endpoints are attainable, but intervening functions may be missing. Our main result, Theorem~\ref{classification}, separates the cost of testing one target from that of testing the entire interval. The parameter is the family of Boolean functions describing how the context responds locally to the choices of replacements. We first fix this family, allow arbitrary vocabularies and distinguish tables from terms throughout. Theorem~\ref{variable} then treats arity and the label family as input.

\paragraph{Related work.}
The representation of ternary functions by hazard-free circuit operations has a long history, including work of Mukaidono discussed in \cite{hazard}. We give the short representation argument needed here. Schaefer's classification and its refinements \cite{schaefer,allender} provide a background for the single-target problem. In coverage, universal choices activate groups of constraints, as in existentially restricted quantified constraint satisfaction \cite{chen}. There is an additional order on these choices, as well as a restriction on which implications can occur. The graph below is closely related to the graph of minimally infeasible partial assignments in binary aggregation \cite{dokow,agg}. We take both level sets of each response function and retain the sign and the supplying function of each clause. These data matter for coverage even when the unlabelled dependencies are unchanged. The related extremal questions are studied separately in \cite{bound,spectrum}. We use no extremal estimates from those works.

\section{Semantics and the Boolean profile}

Write $V=\{0,u,1\}$, $u=1/2$. Negation is $1-x$ and conjunction and disjunction are minimum and maximum in the numerical order. Constants $0,1$ are available. In the information order $\io$, $u$ lies below the two incomparable Boolean values. We use its product order on assignments. A total assignment has no $u$. In $\K$ only $1$ is designated, in $\LP$ both $u$ and $1$ are designated. Interderivability means agreement on designation at every assignment.

For finite $Y$ put $M_Y=\bigvee_{x\in Y}(x\wedge\neg x)$. For $v\in V^Y$ let $m_v$ be the conjunction of the literals fixed true by $v$ and write $D_A=\bigvee_{v\in A}m_v$. Empty meets and joins denote $1$ and $0$.

\begin{lemma}\label{normal}
Term functions are exactly the information-monotone functions that are Boolean on total inputs. In $\K$ the least and greatest members of the interderivability class of $t$ in information order are
\[
             l=t\vee M_Y,\qquad h=D_{t^{-1}(1)}.
\]
Every member can be obtained by using $h$ on an upset and $l$ elsewhere, and every such choice works. In $\LP$ take the negations, in the same order, of the endpoints for $\neg t$ in $\K$.
\end{lemma}
\begin{proof}
The operations preserve the stated properties. For the converse, the sets $T,Z$ of ones and zeros are disjoint upsets covering all total points. Points from opposite sets have no common refinement. Hence $(D_T\vee M_Y)\wedge\neg D_Z$ is one on $T$, zero on $Z$ and $u$ elsewhere. For fixed $T$, the smallest possible zero set consists of total points outside $T$. The largest consists of points with no total refinement in $T$. These give $l,h$, respectively. Their only differing pair of values is $(u,0)$. Choosing the upper value on an upset preserves monotonicity and totality, and the zero set of any member supplies such an upset. Negation preserves information order and identifies the two equivalence relations.
\end{proof}

The input uses atoms $X$, vocabularies $Y_i\subseteq X$, reference terms $t_i$ over $Y_i$ for $1\le i\le b$, and a context $C(z_1,\ldots,z_b;X)$. Every occurrence of $z_i$ receives the same term over $Y_i$, interderivable with $t_i$. There is no bound on its length. Put $L=C(\boldsymbol l;X)$ and $U=C(\boldsymbol h;X)$. Our observation $o$ is either the identity or the indicator of the value $1$ in $\K$ and of the value $0$ in $\LP$. Complementing the designation bit in $\LP$ preserves equality and makes it monotone. Use information order for the identity and $0<1$ for the bit.

The problem $\Single$ asks whether the observation of a supplied term $H$ can be obtained. In particular $oL\le oH\le oU$ must hold pointwise. The problem $\Cover$ asks whether every term satisfying this condition can be realized, with replacements allowed to depend on the target.

\begin{proposition}\label{profile}
Let $W$ consist of the assignments where the observations of $L,U$ differ. Define $vR_iw$ by $v|_{Y_i}\io w|_{Y_i}$. For $v\in W$ let $g_v(a)$ indicate that the context gives the upper observation when the endpoints are chosen according to $a\in\{0,1\}^b$, with $1$ meaning $h_i$. Then $g_v$ is monotone and nonconstant, and $v\io w$ in $W$ implies $g_v\le g_w$ pointwise. The intermediate targets correspond precisely to upsets $P$ of $W$. Their realization is equivalent to
\[
 a_i(v)\le a_i(w)\quad(vR_iw),\qquad
 g_v(a(v))=\mathbf1_P(v)\quad(v\in W).
\]
\end{proposition}
\begin{proof}
There are just two possible observations at each active point. The upper one persists under refinement within $W$, for any fixed endpoint vector and for any intermediate term. This gives both monotonicities. Use $U$ on the global upward closure of $P$ and $L$ elsewhere to realize the target as a term by Lemma~\ref{normal}. A replacement gives an upset of projections. Conversely the upward closure of the projections with bit one respects all specified zeros by the displayed comparisons. This works even on a subset of the points.
\end{proof}

\section{The classification}

Fix $b\ge1$ and a nonempty family $\Gamma$ of nonconstant monotone Boolean functions on $b$ inputs. In the table model we are given $W$, its order, the preorders $R_i$ extending it, the order-preserving labels $g_v\in\Gamma$, and for $\Single$ the target signs. A positive sign requests output one. In the formula model we are given the syntax just described, with the promise that active labels belong to $\Gamma$. In both models the results hold on realizable profiles. The table algorithms also work on abstract profiles with the stated order properties. The promises do not include an efficient recognition algorithm for the allowed labels.

For $g\in\Gamma$, $\Pos(g)$ consists of the minimal sets of inputs whose being zero forces zero, and $\Neg(g)$ consists of the minimal sets whose being one forces one. A positive request imposes the clauses $\bigvee_{i\in S}a_i(v)$ for $S\in\Pos(g)$. A negative one imposes $\bigvee_{i\in S}\neg a_i(v)$ for $S\in\Neg(g)$. This follows by minimizing a certificate for the opposite output. The comparisons are permanent implications.

The vertices of $\D$ are the types $+i,-i$ of literals, with opposite denoted by a bar. For each pair $x,y$ of different literals of any one local clause include $\op x\to y$ and $\op y\to x$. These are potential dependencies. If the clause is long, the other literals must first be falsified to get the corresponding implications. Write $[x]$ for the strongly connected component of $x$. A pair is \emph{recurrent} if $[\op x]=[y]$, equivalently $[\op y]=[x]$ by contraposition.

\begin{theorem}\label{classification}
Use the first applicable test, in descending order.
\begin{enumerate}[label=\Roman*.,start=1]
\item[\textnormal{V.}] Three literals of one clause have all three pairs recurrent.
\item[\textnormal{IV.}] Three literals of one clause have at least two recurrent pairs.
\item[\textnormal{III.}] A clause of size at least three has a recurrent pair, or some $g\le h$ in $\Gamma$, possibly equal, have a positive clause of $g$ and a negative clause of $h$ each containing a recurrent pair.
\item[\textnormal{II.}] The graph has a directed cycle.
\item[\textnormal{I.}] The graph is acyclic.
\end{enumerate}
For either logic and observation the bounds are as follows. In each pair of columns the first concerns $\Single$ and the second $\Cover$. The last column restricts formula coverage to a common reference atom $p$.
\begin{center}\small
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lccccc@{}}
\toprule
&\multicolumn{2}{c}{Tables}&\multicolumn{2}{c}{Formulas}&Common atom\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Case & Single & Coverage & Single & Coverage & Coverage\\\midrule
I & $\AC$ & $\AC$ & $\coNP$ & $\PPi$ & $\coNP$\\
II & $\NL$ & $\NL$ & $\PS$ & $\PS$ & $\PS$\\
III & $\NL$ & $\coNP$ & $\PS$ & $\coNE$ & $\coNE$\\
IV & $\Pp$ & $\coNP$ & $\EX$ & $\coNE$ & $\coNE$\\
V & $\NP$ & $\PPi$ & $\NE$ & $\EPi$ & $\EPi$\\\bottomrule
\end{tabular*}
\end{center}
Entries denote completeness except for $\AC$, which denotes membership. The single-target formula column is unchanged for the common atom. Reductions are logspace many-one for $\NL,\Pp$ and polynomial-time many-one otherwise. We use $\EPi$ for one universal and one existential block of exponential length with an exponential-time deterministic test.
\end{theorem}

For example, the singleton family $x\wedge(y\vee z)$ is in I, the two binary operations meet and join together are in II, and ternary majority alone is in III. The family $x\vee y\vee z,x\wedge y,x\wedge z$ is in IV. Adding $y\wedge z$ puts it in V. Given both clause lists, the test is polynomial in their total length. To test $g\le h$ check that each minimal one set of $g$ contains a minimal one set of $h$.

\section{Upper bounds}

\begin{lemma}\label{peel}
Outside V, if unit propagation terminates consistently, satisfiability is equivalent to satisfiability of the remaining binary clauses.
\end{lemma}
\begin{proof}
Delete satisfied clauses and false literals. The condensation of $\D$ carries an order-reversing involution. Take a source $A$ among remaining components. If $A\ne\op A$, set the free literals in $A$ false and their opposites true. Any clause meeting $A$ at $x$ has another literal $y$. Since $\op y\to x$ and $A$ is a source, $y$ lies in $\op A$. The same reasoning applies to permanent implications using a type-preserving step. Thus every touched clause is satisfied in full. Untouched clauses keep their lengths and a binary solution restricts to them.

A self-opposite source is isolated. By the same argument every remaining clause meeting it lies inside it. A long clause there would witness V, so we use a solution of its binary part. Removing the processed components proves the claim by induction.
\end{proof}

This yields polynomial time on tables through IV, using the implication criterion for 2-CNF \cite{apt}. Expanding a formula input takes at most exponential time, including the search for total refinements in Lemma~\ref{normal}. In V guess all bits and check the constraints. For coverage in V, quantify the sign table universally before guessing bits and accept invalid sign tables automatically. In III and IV a failed coverage test can be certified by an upset followed by the deterministic single-target test.

\begin{lemma}\label{walk}
In I--III the single-target test is in $\NL$ on tables and in $\PS$ on formulas.
\end{lemma}
\begin{proof}
Close under all unit rules, continuing even if opposite literals occur. A clause with head $x$ has as premises the complements of its other literals. At most one premise lies in $[x]$, since two would witness IV. All others lie in strictly earlier components. Search backwards for a proof, verifying earlier premises one at a time by recursive calls, then replacing the current goal by the internal premise if present. The stack depth is at most $2b$ and each run within a component can be limited to $2b|W|$ steps. Indeed, choosing derivations of earliest possible stage makes stages decrease strictly on each branch. The nondeterministic computation must succeed on all successive calls. Each frame needs a row, a rule and a counter. Formula rows and counters have polynomial length, and endpoints can be recomputed in polynomial space.

Reject on derivable opposites. Otherwise use the two implications of any pair whose remaining clause literals can all be certified false. These implications are sound even if they involve an already assigned variable, and contain the whole residual binary graph. By Lemma~\ref{peel}, mutual reachability of opposite literals detects the remaining failures. Complementation in logarithmic space \cite{immerman} and deterministic simulation in polynomial space give the bounds. Testing intermediacy fits within the same resources.
\end{proof}

\paragraph{Coverage in II.}
Call a sign recurrent if it supplies a recurrent binary. All recurrent signs are jointly consistent with an upset. A positive below a negative would give the forbidden comparison of III, including at the same row. Partial signs extend to an upset exactly when no such ordered opposite pair occurs, by upward closure.

A failure needs full signs at at most $2(1+b)^{2b}$ exceptional rows, together with recurrent binaries compatible with those signs. Indeed, take two unit trees deriving opposites and suppress unary recurrent and permanent steps. Each remaining descent strictly decreases the component, and each node has at most $b$ children. This gives the bound. If propagation is consistent, the two paths witnessing a binary contradiction project to a closed walk of types. Every nonpermanent step is recurrent and hence comes from an original binary. No other local signs are needed. Guess the exceptional rows, check their consistency and include every compatible recurrent binary. All signs used extend jointly, so a contradiction is decisive. Lemma~\ref{walk} applies to the selected clauses with the original type graph. This proves both II bounds.

\paragraph{Case I.}
Only the two bounded trees can occur. Permanent chains collapse by transitivity, so on the selected rows one need only check their induced comparisons. Enumerating all bounded tuples, signs and bits in parallel gives constant-depth polynomial-size circuits with unbounded fan-in. On formulas, guessing the rows and signs and computing endpoints with an $\NP$ oracle puts noncoverage in $\Sigma_2^{\mathsf P}$. For $t_i=p$, $h_i=p$ and no oracle is needed.

For $\Single$ there is a stronger certificate of failure. Work in $\K$. Violation of the lower inequality is visible at a point. To certify failure of the upper inequality for a required Boolean value, use $1$ at designated projections, $u$ at undesignated projections with exhibited true total refinements, and $0$ at the rest. This vector refines the true upper vector. If the required value is still absent it was absent before, and exhibiting a witness wherever possible gives the exact vector. For bit observation the only upper requirement is a one.

For an intermediate but unrealizable target guess the bounded rows. At a designated projection permit only $1$, at an undesignated total projection only $0$, and elsewhere permit $0,u$, restricting to $u$ when a true total refinement is exhibited. Test all information-monotone choices on these rows against the requested observations. Failure is sound because all actual choices were allowed. With all available witnesses supplied, selected zeros can be closed upwards without meeting a required one or a selected $u$. Adding all undesignated totals now gives a genuine zero set. Thus the certificate is complete and polynomial in length.

\section{Realizing constraints by actual substitutions}

We give details of the reductions because arbitrary implications between labelled rows need not be projections of the same global assignments. All constructions first use $\K$. Negating the references and target and replacing the context by $\neg C(\neg\boldsymbol z;X)$ transfers them to $\LP$. Simultaneously changing the common input $p$ to $\neg p$ in this construction restores a reference equivalent in value to $p$.

\begin{lemma}\label{compile}
Use private coordinate blocks for the projections, and a total address outside them for each group. A group can be a single row or two comparable rows differing in one coordinate $c$ from $u$ to $1$, with labels $g\le h$ in the latter case. Suppose common projected coordinates $p,d$ are fixed to $0,u$ there. With reference $p$ one can activate exactly these rows with the stated labels, for both observations.
\end{lemma}
\begin{proof}
The endpoints there are $u,0$. Let $G_g$ be a positive formula for $g$ applied to $\neg z_i$. It evaluates on the chain $\{u,1\}$, coding the chosen bits. For each base row $v$ take $\Delta_v$ to be the join of $x\vee\neg x$ over its undetermined coordinates. In a pair replace the summand for $c$ by $\neg c$. Use
\[
  C=M_X\vee\bigvee_{v\ {\rm base}}\bigl(m_v\wedge(\Delta_v\vee B_v)\bigr),
  \qquad B_v=G_g\ \text{or}\ G_g\vee(c\wedge G_h).
\]
On a pair we read $g$ and $g\vee h=h$. In a partial assignment a guard below one is absorbed by $M_X$, and a matching base refined outside its group has $\Delta_v=1$. At total assignments $d$ is determined. A step to zero is obtained by reversing the literal on $c$. Replacing $B_v$ by the required constant gives a target for any assignment of signs to singleton groups.
\end{proof}

For a discrete global order, private blocks can realize arbitrary finite preorders by encoding the set of predecessors with $1$ for membership and $u$ otherwise. We will also use total private variable names, with $u$ on low rows and $1$ on high rows in one further coordinate. All lows of a given name then precede all its highs. Keep distinct ordinary lows incomparable by giving each a private address in pairs $(1,u),(u,1)$, with all ones on highs. An independent field has all $u$ on lows and the individual binary address on highs. Thus all intended comparisons hold and relaxing a single sign never requires changing another occurrence.

\paragraph{Lower bounds in I.}
Use twin rows with identical projections, a total input block $U$ and a distinguishing Boolean coordinate outside the projections. For a fixed $g\in\Gamma$, guard the twins by a Boolean formula $\varphi(U)$. Require opposite signs by using the distinguishing literal in place of $B_v$. Both single realization and coverage fail exactly when $\varphi$ is satisfiable. For arbitrary-reference coverage omit the guard, include a common block $Z$ of undetermined coordinates and put $t_i=p\vee\neg\Phi(U,Z)$. The upper endpoint is zero precisely if $\forall Z\,\Phi(U,Z)$ holds, and otherwise both endpoints agree at $u$. Thus noncoverage expresses $\exists U\forall Z\,\Phi(U,Z)$. These guards are polynomial in size by the address construction in Section~\ref{succinct}.

\subsection{Variables, pins and paths}

An ordinary positive clause is placed at a low row and an ordinary negative clause at a high row. Each abstract variable has an index. Compare all its lows to all its highs in that projection. The largest low bit is at most the smallest high bit, with empty extrema zero and one. A common value in the interval preserves all these clauses by increasing lows and decreasing highs. Conversely a common value can be copied to every occurrence.

To pin an essential index $i$, take a fresh low and high labelled by a function depending on $i$, requesting one and zero respectively. Compare them on every index except $i$. Monotonicity forces the $i$ bits to be one and zero. Adjacent inputs witnessing essentiality realize this requirement. In projection $i$ use the low to force one at a high, or the high to force zero at a low. Keep other names private. Every essential index occurs in a clause of each sign, by minimizing the two certificates at such adjacent inputs.

For $S\in\Pos(g)$, setting external bits to one reduces $g$ to the disjunction on $S$, by minimality. At a low such external bits can be free and maximized. Pin unwanted positions of $S$ to zero. Dually set external bits to zero at a high and pin unwanted positions of a negative clause to one. This realizes subclauses, including either unit on an essential index. If an ordinary sign is reversed we can set that low to all zeros or that high to all ones. This only relaxes the comparisons, including in the auxiliary rows used for pinning.

\begin{lemma}\label{paths}
A positive-length directed path from type $x$ to type $y$ implements implication between those literal values on distinct variables. Within a cyclic component it implements equality by paths in both directions.
\end{lemma}
\begin{proof}
Use a reduced binary for each edge and fresh variables at internal vertices, even for repeated types. Consistent endpoints extend by copying the initial literal value along the interior. For equality use disjoint interiors, taking a cycle to copy the same type.
\end{proof}

\paragraph{Single-target hardness.}
On a cycle encode all vertices of a directed graph by the same literal type, force the source true and the sink false, and implement implications along the edges. This is feasible exactly for nonreachability, using reachable vertices for the true set. The global order is discrete, and reversed ordinary signs only relax the instance. This also proves the table lower bound for coverage in II.

If $xy,xz$ are recurrent in one clause, $[x]=[\op y]=[\op z]$. Reduce to these three positions and copy arbitrary bits to $x,\op y,\op z$. This implements a Horn rule with two premises. Use it for an AND gate and two implications for an OR gate. With inputs fixed and the output forced false the system is feasible exactly when the monotone circuit outputs zero, by induction on gates \cite{gold}. If $yz$ is recurrent too, all six types lie in one component. Both polarities can then be copied to every position, implementing any 3-CNF, with fresh copies for repeated variables. These give the IV and V lower bounds.

\section{How coverage selects implications}

\begin{lemma}\label{switch}
In III--V there is a construction in which admissible signs can select either of two implications on independent endpoints. Every other admissible choice is a relaxation of one of these two systems. The components of the two implications can be oriented so that the first reaches the second.
\end{lemma}

\begin{proof}
First suppose $g\le h$ with recurrent binaries $S\in\Pos(g)$ and $T\in\Neg(h)$. At rows $v\io w$ with these labels bound $a_i(v)$ above by a variable $\alpha_i$ for $i\in S$, and $a_j(w)$ below by $\beta_j$ for $j\in T$. For signs $(+,+)$ the exact condition is $\bigvee_{i\in S}\alpha_i$, by maximizing $v$ within its bounds and setting $w$ to all ones. For $(-,-)$ the condition is $\bigvee_{j\in T}\neg\beta_j$, using all zeros at $v$ and minimizing $w$. For $(-,+)$ the two extreme vectors work. Necessity follows from the certificates $S,T$.

Here is a projection construction including $S\cap T\ne\varnothing$. Give the first and second ports private variables $s,t$ at each shared index. In the private block encode the order generated by
\[
  L_s<H_s,\qquad L_t<H_t,\qquad L_t<M<H_s
\]
using predecessor sets. $L,H$ denote ordinary low and high occurrences and $M$ denotes both special rows. Use a total name for this group of roles. On an index with only one port discard the unused roles. With neither port isolate $M$. A common coordinate $c$ included in every vocabulary has the values
\[
\begin{array}{c|cccccc}
 &L_s&H_s&L_t&H_t&v&w\\ \hline
 c&u&0&1&1&u&1 .
\end{array}
\]
Thus $L_t$ cannot precede $H_s$. Besides the ordinary comparisons the desired comparisons are precisely $v<w$, $v<H_s$ and $L_t<w$, where present. Include $v$ in the low maximum for $s$ and $w$ in the high minimum for $t$. The intervals for common values are independent.

For precision about simultaneous use of $c$, connect each port to its intended variable by two private paths of Lemma~\ref{paths}, lengthened around cycles to at least four edges each. Each ordinary row incident with a port is incident with just that port and a fresh internal variable, apart from private pins. Other ordinary lows have $c=u$ and other highs have $c=1$. No ordinary variable has both a low forced to $1$ in this coordinate and a high forced to $0$, since the path interiors are disjoint. A fresh pin joined to an exceptional high uses $u$ at its low and one joined to an exceptional low uses $1$ at its high. Within each ordered role diagram give each ordinary role its own address field. Use incomparable address codes in pairs $(1,u),(u,1)$ at that role, all ones at every strictly higher role and all $u$ elsewhere. This separates distinct occurrences of a role without changing any required comparison. Both special rows have the same private fields at $M$. All required ordinary comparisons therefore survive. The only global comparison in the group is the single refinement of $c$.

To connect the components take $i\in S,j\in T$. If $i=j$ they have a common type up to orientation. Otherwise choose $Q\in\Neg(g)$ containing $i$ and $R\in\Pos(h)$ containing $j$. They intersect since $g\le h$. For $m\in Q\cap R$ distinct from both we have $+i\to-m\to+j$. For $m=i$ use $-i\to+j$, and for $m=j$ use $+i\to-j$. A recurrent pair can be read in either contrapositive orientation, giving the desired connection.

It remains to treat a long clause with a recurrent pair. Start with $S\in\Pos(g)$, recurrent $ij$ and $k\in S\setminus\{i,j\}$. Offer two disjunctions $A,B$ on separate copies of $i,j$, optionally reduced to units. Use four rows labelled $g$ with only $w<y$ globally. On the private $k$ block use a common name and assign these fields.
\[
\begin{array}{c|cccc}
 &x&w&y&z\\ \hline
 & (u,1)&(1,u)&(1,1)&(1,0).
\end{array}
\]
These give exactly $xR_ky,wR_ky,wR_kz$ as strict comparisons. Elsewhere $y$ copies $w$. Use $x,w$ as lows for the two sets of ports and isolate $z$ on these indices. At $x,w$ pin surplus positions of $S$ to zero. At $y,z$ pin essential external positions to one, using private names shared with $w$ where necessary. Give $w,y$ the same global marker, distinct from those of $x,z$. They differ in just the second $k$ coordinate.

Write $X,W',Y,Z$ for the four signs as bits. In addition to $W'\le Y$ the exact requirements are
\[
                X\wedge\neg Y\ \Longrightarrow A,\qquad
                W'\wedge\neg Z\ \Longrightarrow B.
\]
Indeed a negative blocking row forces every bit in $S$ to zero, in particular $k$. Conversely set external positions to one. Clear $S$ at a negative low. At a positive low use $k$ if the corresponding blocker is positive, and otherwise use one available port. At $y$ copy $w$ except for setting $k=Y$, and at $z$ set all of $S$ to $Z$. These choices satisfy the private comparisons and the port bounds. The two requirements cannot be active together. Patterns $1000$ and $1110$ select them separately. Both implications can use the same component.

For a long negative clause apply the preceding construction to the dual functions $g^*(a)=1-g(1-a)$, reverse the orders and signs and complement all bits. Recode the low and high roles in reverse, exchanging $x,z$ and $w,y$ in the displayed field, which reverses its comparisons. This gives a construction using the original functions. In either construction necessity uses the specified ordinary signs. For sufficiency, any reversed ordinary sign can subsequently be relaxed as above, leaving the special rows fixed.
\end{proof}

\paragraph{Coverage in III and IV.}
We give the required restricted forbidden-pair path reduction explicitly, for comparison with \cite{pathsref}. German \cite{german} studies restrictions on the width of layers in forbidden-pair path instances. The synchronized search in Section~\ref{uniform} uses a common index forced by two conflicting labels. There is no bound on the number of row literals in a layer. For a 3-CNF, list all literal positions $q=(k,h)$. Between consecutive variable vertices $V_i,V_{i+1}$ put two branches for the truth values $a$. Each passes through vertices $E_{i,a,q}$ for \emph{all} positions in order. Connect the last variable vertex to the first clause vertex. Between clause vertices $C_k,C_{k+1}$ choose one of three vertices $J_{k,h}$. For the variable $i$ occurring at $q$ and the value $a$ falsifying the occurrence, forbid the pair $E_{i,a,q},J_{k,h}$. The pairs are disjoint. A path avoiding simultaneous use of both members of any pair is exactly an assignment with a chosen true occurrence in every clause.

Split each vertex into entrance and exit. For each forbidden pair allow a choice of its two internal edges by Lemma~\ref{switch}. All other required edges are ordinary implications. The variable and clause segments use the respective cyclic components, joined by the path in that lemma or a cycle when the types agree. Force one at the start and zero at the end. A satisfying assignment yields a choice enabling the whole path and hence a failure of coverage. For an unsatisfiable formula no such choice connects the ends. Reachability values solve all enabled implications and extend over the private paths and rows. Relaxed signs preserve feasibility. This proves $\coNP$-hardness.

\paragraph{Coverage in V.}
Use the long-clause construction with alternative units copied to a universal bit and its complement in the common component. Translate the matrix of a universally then existentially quantified 3-CNF by the single-target construction. Every universal assignment has a canonical sign pattern. Any remaining pattern only relaxes a partial assignment and ordinary signs. Thus coverage is equivalent to truth of the quantified formula.

\section{Succinct inputs and the size of the reductions}\label{succinct}

The explicit reductions enumerate vertices, roles and occurrences with logarithmic counters. Paths and pin templates are fixed for $\Gamma$. A comparison uses name equality and a fixed role test, so the reductions to tables have the asserted space bound. For formula hardness we give the address details to avoid assuming that arbitrary succinct tables have short term representations.

\paragraph{Address selection.}
Use polynomially many external marker bits. Require their totality by conjoining $x\vee\neg x$ for these bits and test the validity of the address by a Boolean formula. For a coordinate $x$ outside the marker let $b_0,b_1,b_u$ indicate its prescribed base symbol at a total address. Replace its factor in $m_v$ by
\[
           (b_0\wedge\neg x)\vee(b_1\wedge x)\vee b_u
\]
and its contribution to $\Delta_v$ by $b_u\wedge(x\vee\neg x)$ with the special change of Lemma~\ref{compile} on the distinguished coordinate. Conjoin the address guard to the base test. Disjoin over the polynomially many role templates, using a fixed positive formula for each label. A partial address cannot pass the guard at value one. On total addresses the proof of Lemma~\ref{compile} applies verbatim. Private names, the low and high address fields and fixed role orders require no exponentially long predecessor vector. Sign constants for prescribed targets are obtained by the same address tests.

\paragraph{Machines.}
For polynomial-space hardness take the configuration graph of a deterministic polynomial-space machine for the complement with a canonical accepting configuration. A successor test is a conjunction of local consistency checks. For exponential time use a deterministic one-tape machine for the complement with time padded to a power of two and an absorbing output at the first cell. A cell of its tableau is determined by three preceding cells, including the state at the head. Encode every bit and its complement on separate wires. Fixed positive formulas of the paired inputs compute each output and its complement. Time, cell and gate indices now specify the exponential monotone circuit used above. A larger exponential bound allows the return to the first cell. The tests for inputs and gate incidences use only polynomial-size formulas.

\paragraph{Function tables.}
Use the completeness of DQBF and of the two-block universal-first alternating dependency problem \cite[Proposition 3.2 and Theorem 3.11]{dqbf}. Introduce one bit for every entry of each quantified Boolean function. For each assignment to the base arguments evaluate the matrix by reading the entries indexed by the specified dependency projections. Existential gate variables for that row enforce all gate equivalences in 3-CNF and a true output. Constants use pinned bits. In the alternating case all universal table bits precede all existential variables. The tables correspond bijectively to the function choices, and the gate values are forced once the tables are fixed. The resulting exponential CNFs give the V bounds. The existential construction followed by the forbidden-pair reduction gives the coverage bounds in III and IV.

A clause address consists of a row and a position in a polynomial template. A variable address consists of a function and its arguments, or a gate and a row. The variable branches visit all positions so that adjacency never requires a search for the next occurrence. Equality, binary increment, bounds and projections have polynomial formula size. Taking a disjunction over template positions and adding a fixed number of private roles preserves that size. Unused addresses can be excluded by validity tests. Together with the upper bounds this completes the proof of Theorem~\ref{classification}.

\section{When the arity is part of the input}\label{uniform}

We now list all indices and give $\Gamma$ as a list of monotone Boolean formulas over them. In tables each row points to one of these formulas. We retain the promises on valid labels and assume the indicated case is promised. Formula evaluation here concerns syntax trees. Width refers to the largest support in either minimal clause list, regardless of the syntactic size of the formula.

\begin{theorem}\label{variable}
For the uniform problem the following are completeness results under the reductions of Theorem~\ref{classification}. Each combined row applies to each of its cases separately.
\begin{center}\small
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}llcccc@{}}
\toprule
&&\multicolumn{2}{c}{Tables}&\multicolumn{2}{c}{Formulas}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
Width & Case & Single & Coverage & Single & Coverage\\\midrule
Any & I, II, III & $\Pp$ & $\coNP$ & $\PS$ & $\coNE$\\
 & IV & $\Pp$ & $\coNP$ & $\EX$ & $\coNE$\\
 & V & $\NP$ & $\PPi$ & $\NE$ & $\EPi$\\\midrule
At most two & I & $\NL$ & $\NL$ & $\coNP$ & $\PPi$\\
 & II & $\NL$ & $\NL$ & $\PS$ & $\PS$\\
 & III & $\NL$ & $\coNP$ & $\PS$ & $\coNE$\\\bottomrule
\end{tabular*}
\end{center}
For common reference $p$ only the last column in binary case I changes, to $\coNP$. All lower bounds hold already with essential arity at most three.
\end{theorem}

\subsection{General width}

For explicit data, Lemma~\ref{peel} works without enumerating minimal supports. For a positive row maximize the free bits. Failure gives a contradiction. Failure on lowering only free bit $i$ forces it true. Test negative rows dually and iterate with the permanent implications. After stabilization test pairs of free bits together. Failure on lowering two bits now gives a minimal certificate using both, hence exactly that residual binary. Conversely every residual binary fails its pair test. This gives polynomial time outside V. For formulas, the stack of Lemma~\ref{walk} has polynomial depth. Enumerate minimal supports in polynomial space by trying subsets and testing single deletions, using the listed functions for the graph and evaluating the induced response at a row for its actual clauses. This proves the space bounds. Expansion, sign guesses and bit guesses give the other upper bounds as before.

For hardness in I, level a monotone binary circuit with fixed inputs, with one index $X_\ell$ for all signals at level $\ell$ and two further indices $Y_{\ell,1},Y_{\ell,2}$ for auxiliary variables. Distinct signals may use the same index on different private names. For inputs $u,v$ and output $w$ between levels introduce private $a,c$ on the two auxiliary indices and impose
\[
           \neg u\vee\neg a,\qquad \neg v\vee\neg c .
\]
For AND add $w\vee a\vee c$, for OR add $w\vee a$ and $w\vee c$. Use disjunction labels at lows, conjunction labels at highs and projections for units. Ones propagate. Actual signal values with $a=\neg u,c=\neg v$ solve all gate clauses. Requiring output zero tests the complement of circuit value. Leveling is possible in logspace by parallel updates of all gates for as many rounds as there are gates, retaining inputs through copy gates.

The order beginning with
\[
        B=(+X_0,-Y_{0,1},-Y_{0,2},+X_1,\ldots,+X_d)
\]
and continuing with the opposites in reverse is topological. Edges between the two auxiliaries go from the first to the second half. On formulas use the choice tree of the negation of a fully quantified Boolean formula, AND for universal and OR for existential nodes, with the negated matrix evaluated at leaves. Level and assignment prefix suffice for a node address. Polynomial depth gives polynomially many indices, proving $\PS$-hardness.

For coverage represent each input variable of a 3-CNF by two signals on separate names of index $X_0$, one for each polarity. Use the four rows of Lemma~\ref{switch} on the binary disjunction $X_0\vee K$ with fresh index $K$ in the blocking role. Each low has just one port, a different signal, so no recurrence is needed. A negative blocker forces its $K$ bit zero. A positive low then requires its signal if blocked and can use $K$ otherwise. The same two exclusive patterns force either signal. Prepend $-K$ and append $+K$ to the graph order, preserving acyclicity. A monotone circuit evaluates the CNF from these signals, with output required zero. A satisfying assignment chooses signs forcing a contradiction. For an unsatisfiable formula every partial choice extends to one true signal per pair, giving a feasible circuit evaluation. This proves $\coNP$-hardness. Use the existential exponential CNF of Section~\ref{succinct} and a balanced conjunction tree over clauses for $\coNE$-hardness. Its depth and address length are polynomial.

Add a binary meet and join on a fresh pair for II, or majority on three fresh indices for III. Unused labels are allowed. The disjoint additions preserve the reductions. IV and V use the fixed families already exhibited.

\subsection{Binary width and synchronized paths}

For single targets the table problem is 2-SAT. All clauses can be generated with logarithmic work space by evaluating a formula at extreme inputs and testing single deletions, using Boolean formula evaluation in logarithmic space \cite{buss}. Coverage in III has the previous upper bounds. The key issue is coverage in I and II, since the exceptional-row bound is no longer constant.

Order the components in symmetric topological order by removing opposite source and sink pairs, leaving self-opposite components in the middle as in Lemma~\ref{peel}. Assign ranks $-r,\ldots,-1$ to the first half, zero to all self-opposite components, and opposite ranks to the other half. Rank increases strictly between different components along an edge. A local binary is \emph{crossing} when both its literals have positive rank. Each of its two implication arcs then goes from a negative to a positive rank. The label of a local arc or unit is the row and sign supplying it. Permanent comparisons have no label.

\begin{lemma}\label{shared}
In I and II two noncrossing local binaries whose labels cannot belong to the same target share exactly one index.
\end{lemma}
\begin{proof}
Every function here is a projection, a binary meet or join, or $(x\vee y)\wedge z$ or $(x\wedge y)\vee z$ on distinct indices. Indeed if neither list contains a unit, every essential type has an outgoing arc in the function's own graph. A cycle then alternates signs, giving III by self-comparison. A minimal true singleton $z$ gives $g=z\vee f$. Removing $z$ from the positive supports of $g$ gives only units for $f$ unless $g$ is a projection. Thus $f$ is a meet of at most two variables by the negative width bound. The other case is dual.

Incompatible labels give $g\le h$ with $S=\{x,y\}\in\Pos(g)$ and $T=\{s,t\}\in\Neg(h)$. Equal supports would supply mutually reverse arcs and give III. Suppose the supports are disjoint. A minimal true singleton of $g$ belongs to $S$, say $x$. Then $h$ accepts $x$ alone, hence $h=x\vee(s\wedge t)$. A minimal true support of $g$ avoiding $x$ contains $y$ and cannot contain $T$ by width, a contradiction. Dually $h$ has no positive unit. Thus $g=(x\vee y)\wedge z$ and $h=(s\wedge t)\vee d$. We need $z=d$, since otherwise at least one of $\{x,z\},\{y,z\}$ avoids $d$ and cannot contain $T$. Writing $\rho$ for rank, the arcs give
\[
 \max(\rho(+x),\rho(+y))\le\rho(-z)\le\min(\rho(+s),\rho(+t)).
\]
The two ranks on the left sum to a nonnegative number, those on the right to a nonpositive one. Thus all four are zero. Arcs at rank zero are internal and both pairs are recurrent, again impossible.
\end{proof}

\paragraph{Searching for a failed target.}
Use the graph of all possible binary implications on concrete row literals, including contrapositives. Two opposite literals mutually reachable without units give a contradiction. Their closed walk projects to recurrent arcs, so all labels used are jointly compatible in I and II. Otherwise seek two units $p,a$, possibly the same, and a path $p\leadsto\op a$ of length possibly zero. For any fixed target this criterion is complete. Close its units forward. Opposites reached from two units concatenate to the required path by contraposition. A consistent closure satisfies every touched binary, so one can restrict a solution of the binary part to the untouched variables.

Retain the two unit labels. A path entirely at nonpositive ranks is searched directly, and one at nonnegative ranks is reversed by contraposition. If it passes from negative to positive, guess a crossing edge $u\to v$ and retain its label, searching for $p\leadsto u$ and $a\leadsto\op v$. Alternatively cut at a visited rank-zero vertex $t$ and search for $p\leadsto t$ and $a\leadsto\op t$. Both searches now use only nonpositive ranks. Check compatibility of fixed labels at the outset.

Maintain each unfinished path's current vertex, destination and incoming edge from a smaller rank, if any. Process all paths at the least current rank together. On each choose an exit to a larger rank or declare completion at its destination in this rank. Check the labels of the incoming and outgoing edges of all active paths against one another and the fixed labels. Search internally up to the exit tail or destination, admitting only arcs compatible with that list. Internal local labels are recurrent and jointly compatible. Store each exit as the next incoming edge, including while its path waits. All centres are treated at rank zero, using actual internal reachability.

This suffices because two incompatible nonfixed edges would share an index $i$ by Lemma~\ref{shared}. Its incidence on either reflected path has rank $-|\rho(+i)|$. Both labels are therefore checked when that rank is processed, including an entry from an earlier rank. A forgotten edge has already had both endpoint ranks processed. The resulting compatible labels extend to an upset, activating the contradiction. Conversely a failed target supplies either a binary closed walk or exactly such choices of units, cut and paths.

\begin{example}[Why the incoming label is retained]
Take rows $v<w$ and four isolated rows $L,R,A,D$, with $g_v=g_w=(x\vee y)\wedge z$ and respective isolated labels $z,x,x\vee q,y\wedge q$. In addition to the global comparisons use
\[
 R_x:\ A\to w,\ v\to R,\qquad R_y:\ v\to D,\qquad
 R_z:\ L\to w,\qquad R_q:\ A\to D,\ w\to v
\]
and take reflexive transitive closures. The early types can be ordered $+z,-x,+y,+q$. The signs $L+,R-,A+,D-$ supply the units $+z_L,-x_R$ and the crossing edge $+q_D\to-y_D$. Two candidate paths to its ends after reflection are
\[
 \begin{aligned}
 +z_L&\to+z_w\xrightarrow{w-}-x_w\to-x_A\xrightarrow{A+}+q_A\to+q_D,\\
 -x_R&\to-x_v\xrightarrow{v+}+y_v\to+y_D .
 \end{aligned}
\]
At rank $\rho(-x)$ the incoming label $w-$ conflicts with the exit label $v+$. Forgetting the incoming edge would accept an invalid witness. In fact every admissible target works. Set $z_L=z_v=z_w=1$, $x_R=x_v=0$ and use the following values, with $q_v=q_w$ arbitrary.
\[
 \begin{array}{c|rrrrrr}
 (v,w)&x_w=x_A&y_v&y_w&q_A&q_D&y_D\\\hline
 (-,-)&0&0&0&1&1&0\\
 (-,+)&1&0&0&0&0&0\\
 (+,+)&1&1&1&0&0&1
 \end{array}
\]
Unused bits extend along the preorders. Reversing $L$ or $A$ permits all zeros there, and reversing $R$ or $D$ permits all ones. This accounts for all $48$ targets.
\end{example}

\paragraph{Space bound.}
One need not store the order. Represent each component by its least type and compute
\[
 d(A)=|\{B:B\leadsto A\}|-|\{B:A\leadsto B\}|.
\]
This score increases strictly on proper component edges and negates under opposition. Use negative scores first, including the smaller representative from each non-self-opposite zero-score pair on the early side. Order the early side by score and representative and reflect for the late side. Reachability and its complement are both in $\NL$ \cite{immerman}. Each query answer can be guessed and verified, with a fixed nesting depth of loops over type representatives. No erroneous answer has an accepting verification. Each internal path needs fewer than $2b|W|$ steps after cycle deletion, and only a constant number of addresses and counters is retained. This proves $\NL$ for noncoverage and coverage on tables. For formulas the same search uses polynomial space on implicit addresses, as does 2-SAT for a single target.

\paragraph{The acyclic formula improvement.}
In I a binary contradiction must come from units. A path between them changes type at most $2b-1$ times and each permanent stretch compresses by transitivity. Thus $2b+1$ rows suffice. Guess them for noncoverage and recover the binary clauses with a completion oracle as before, or directly for reference $p$.

For single targets use the real bit $[s_i=0]$ in $\K$, which is increasing on projections. On flexible positions it is the endpoint bit. Certify an impossible 2-CNF on the guessed rows with permanent implications and the following tests for individual clauses. The indicated positions are undesignated partial projections.
\begin{itemize}
\item For a positive clause set the indicated terms to $u$, as required if all indicated bits vanish. At the other positions use $1$ if designated and $0$ otherwise, allowing $u$ on an undesignated partial projection with an exhibited true completion. This refines every relevant vector. Absence of the required Boolean output, or of one for bit observation, proves the clause.
\item For a negative clause set the indicated terms to zero and the others to their lower endpoints. A determined Boolean output incompatible with the target persists. For bit observation require a one against a requested zero bit.
\end{itemize}
Both tests are sound without an activity certificate. With all available completions they recover every actual minimal clause on active rows, since essential positions there have distinct endpoints. The 2-CNF contradiction is therefore a polynomial certificate. Violations of intermediacy use the earlier one-row test.

\paragraph{Remaining lower bounds.}
For binary I on tables use layered nonreachability, with one index per level and signal literals alternating sign by level. Every edge implication is homogeneous. Units fix start and end. The signal types in increasing level order followed by their opposites in reverse give acyclicity. Layering uses one copy per time step with waiting edges. The relaxation of reversed signs gives both hardness results. The fixed examples of I, II and III in Theorem~\ref{classification}, using a projection for I, give all remaining binary lower bounds. This completes the proof of Theorem~\ref{variable}.

\section{Scope}

The fixed-family bound on exceptional signs in II depends on the arity. Section~\ref{uniform} shows why a separate argument is needed when this parameter grows. A separate issue is how large a minimal failure can be after the compatible recurrent requests are made available. This is the extremal problem of \cite{bound,spectrum}. Restrictions on the permitted vocabulary intersections may also change the lower bounds, particularly where a comparable pair must share coordinates across several projections.

\end{document}